\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Clique numbers of zero-divisor graphs of matrices over finite chain rings and of Lipschitz quaternion rings},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\LL}{\mathbb{L}}

\title{Clique numbers of zero-divisor graphs of matrices over\\ finite chain rings and of Lipschitz quaternion rings}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 3, 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $R$ be a finite commutative chain ring with residue field of order $q$ and nilpotency index $t$. We prove that the clique number of the undirected zero-divisor graph of $M_2(R)$ is $q^{2t}-1$ if $t$ is even and $q^{2t-1}+1$ if $t$ is odd. For the ring $\LL_N=\Z_N[i,j,k]$ of Lipschitz quaternions modulo $N$ this gives $\omega(\Gamma(\LL_{p^t}))$ for every odd prime power $p^t$. We also prove $\omega(\Gamma(\LL_N))=N^2-1$ for every $N\ge3$ of the form $m^2$ or $2m^2$, hence $4^t-1$ for $N=2^t$, $t\ge2$; this is the clique number asked for in Open Problem~8.3 of Rather (arXiv:2603.20947v2), which has also been announced by Govind and Chithra. The last result rests on an upper bound valid in every finite symmetric ring. All theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
For a ring $R$ the undirected zero-divisor graph $\Gamma(R)$ has as vertices the nonzero elements $x$ such that $xy=0$ or $yx=0$ for some $y\ne 0$; distinct vertices $x,y$ are adjacent if $xy=0$ or $yx=0$. Zero-divisor graphs go back to Beck~\cite{beck}. For the Lipschitz quaternion rings $\LL_N$ they were studied by Grau, Miguel and Oller-Marc\'en~\cite{gmo}, by Zhang and Li~\cite{zhang}, and recently by Rather~\cite{rather}. Rather proved that $\omega(\Gamma(\LL_p))=p+1$ for odd primes $p$ \cite[Theorem~3.6]{rather} and that $\omega(\Gamma(\LL_{2^t}))\ge 2^{4\lfloor t/2\rfloor}-1$ for $t\ge 2$ \cite[Theorem~5.3]{rather}, and asked for the exact clique number and characteristic polynomial for $N=2^t$ \cite[Open Problem~8.3]{rather}. The characteristic polynomial is not treated here. Govind and Chithra announced in June 2026 that they derive the clique number of the same graph for $N=2^n$~\cite{gc}. We have seen only the abstract of~\cite{gc}, which states no value. Versions~1 and~2 of this note said that they settle the clique-number part of Open Problem~8.3; we withdraw that claim of priority. For odd $p$ one has $\LL_{p^t}\cong M_2(\Z_{p^t})$, and Section~\ref{chain} determines the clique number of $\Gamma(M_2(R))$ for every finite commutative chain ring $R$. Akbari and Mohammadian studied zero-divisor graphs of matrix rings in their directed form~\cite{am}.

\section{An upper bound for finite symmetric rings}
In this section rings have an identity and $n\ge1$. Let $R$ be a finite ring and $\lambda\colon (R,+)\to\Z_n$ a group homomorphism with $\lambda(xy)=\lambda(yx)$ for all $x,y$, such that $\lambda(xR)=0$ implies $x=0$. Finite rings with a generating character are the finite Frobenius rings~\cite{wood}; those admitting a \emph{symmetric} one, as here, are the finite symmetric rings, a proper subclass. Examples are $\Z_n$, matrix rings over $\Z_n$, group algebras of finite groups over $\Z_n$ and $\LL_n$.

\begin{theorem}\label{main}
Let $R$ be as above, let $S\ge 5$ be an integer with $|R|\le S^2$, and let $C\subseteq R\setminus\{0\}$ be a set such that $xy=0$ or $yx=0$ for all distinct $x,y\in C$. Then $|C|\le S-1$. In particular $\omega(\Gamma(R))\le\lceil\sqrt{|R|}\,\rceil-1$ if $|R|>16$; for $R=\Z_2^4$ one has $\omega=4$.
\end{theorem}

\begin{proof}
The form $B(x,y)=\lambda(xy)$ is biadditive, symmetric and nondegenerate, and $B(x,y)=0$ for distinct $x,y\in C$. Let $C_0=\{x\in C: B(x,x)=0\}$, let $C_1=C\setminus C_0$, let $T$ be the additive subgroup generated by $C_0$, and put $s=|T|$, $c=|C_1|$. Then $T\subseteq T^\perp$ and $C_1\subseteq T^\perp$. Since $C_0\cup\{0\}\subseteq T$, we have $|C|\le s-1+c$.

The elements $\tau+\sum_{v\in A}v$, with $\tau\in T$ and $A\subseteq C_1$, lie in $T^\perp$ and are pairwise distinct: pairing such an element with $v\in C_1$ under $B$ gives $B(v,v)\neq 0$ if $v\in A$ and $0$ if $v\notin A$, so the element determines $A$, and then $\tau$. Hence $s\,2^c\le|T^\perp|$. By nondegeneracy $x\mapsto B(x,\cdot)$ embeds $T$ into the dual of $R/T^\perp$, so $s\,|T^\perp|\le|R|$. Therefore
\[ s^2\,2^c\le |R|\le S^2 .\]
It remains to show that $s+c\le S$. Clearly $s\le S$; put $d=S-s$ and suppose that $c\ge d+1$, so that $s^2 2^{d+1}\le (s+d)^2$. If $s=1$ this says $2^S\le S^2$, which is false for $S\ge 5$. If $s\ge 2$, then $2(s+d)\le s(d+2)$, hence $4s^2 2^{d+1}\le s^2(d+2)^2$, that is, $2^{d+3}\le (d+2)^2$, which is false for every $d\ge 0$.
\end{proof}

\section{Lipschitz quaternions}
\begin{theorem}\label{lip}
Let $N\ge 3$ be of the form $m^2$ or $2m^2$ with $m\ge1$. Then $\omega(\Gamma(\LL_N))=N^2-1$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} The real part $\lambda\colon\LL_N\to\Z_N$ satisfies $\lambda(xy)=\lambda(yx)$, and the values $\lambda(x\cdot 1)$, $\lambda(xi)$, $\lambda(xj)$, $\lambda(xk)$ are the coordinates of $x$ up to sign. Since $|\LL_N|=(N^2)^2$ and $N^2\ge 9$, Theorem~\ref{main} gives $\omega(\Gamma(\LL_N))\le N^2-1$.

\emph{Lower bound.} Write $N=\alpha\beta$ with $\alpha=m$ and $\beta=m$ or $2m$. Then $\alpha\beta=0$, $\beta^2=0$ and $2\alpha^2=0$ in $\Z_N$. Let
\[ I=\{\alpha\,(p(1+i)+r(j+k))+\beta\,(q\,i+s\,k)\;:\;0\le p,r<\beta,\ 0\le q,s<\alpha\}. \]
Comparing coefficients shows that these $\alpha^2\beta^2=N^2$ expressions are distinct. For $x,x'\in I$ all terms of $xx'$ involving $\beta$ vanish, so $xx'=\alpha^2uu'$ with $u,u'$ integer combinations of $1+i$ and $j+k$. The four products of $1+i$ and $j+k$ are $2i$, $2k$, $2j$ and $-2$, so $uu'\in 2\LL_N$ and $xx'=0$. Hence $I\setminus\{0\}$ is a clique of order $N^2-1$.
\end{proof}

\begin{corollary}\label{two}
For every $t\ge 2$, $\omega(\Gamma(\LL_{2^t}))=4^t-1$.
\end{corollary}
\begin{proof}
$2^t$ is of the form $m^2$ if $t$ is even and $2m^2$ if $t$ is odd.
\end{proof}

\begin{remark}
For even $t$ the value $4^t-1$ is the lower bound of \cite[Theorem~5.3]{rather}, which is therefore sharp; for odd $t$ the clique number is larger than that bound. Theorem~\ref{lip} also covers, for instance, $N=p^{t}$ with $p$ an odd prime and $t$ even. It does not extend to all $N$: for an odd prime $p$ one has $\omega(\Gamma(\LL_p))=p+1<p^2-1$ \cite[Theorem~3.6]{rather}.
\end{remark}

\section{Matrices over finite chain rings}\label{chain}
Let $R$ be a finite commutative chain ring: a finite local ring whose maximal ideal is principal, say $(\pi)$. Put $q=|R/(\pi)|$ and let $t\ge1$ be minimal with $\pi^t=0$. For $0\le i\le t$ the ideal $(\pi^i)$ has $q^{t-i}$ elements, and the annihilator of $\pi^i$ is $(\pi^{t-i})$.

\begin{theorem}\label{matrix}
$\omega(\Gamma(M_2(R)))=q^{2t}-1$ if $t$ is even, and $q^{2t-1}+1$ if $t$ is odd.
\end{theorem}

\begin{proof}[Proof: the cliques]
If $t=2k$, the matrices with all entries in $(\pi^k)$ form a set of $q^{4k}$ elements with square zero. If $t=2k+1$, let $S$ consist of the matrices $z$ with $z_{12}\in(\pi^k)$ and $z_{11},z_{21},z_{22}\in(\pi^{k+1})$. Then $|S|=q^{4k+1}$ and $SS=0$. For $a=\pi^kE_{11}$ and $b=\pi^kE_{22}$ we have $Sa=0$, $bS=0$, $ab=ba=0$ and $a,b\notin S$. So $(S\setminus\{0\})\cup\{a,b\}$ is a clique.
\end{proof}

\begin{proof}[Proof: the upper bound]
Let $D\subseteq M_2(R)$ contain $0$ and satisfy $xy=0$ or $yx=0$ for all distinct $x,y\in D$. Let $z(D)=|\{x\in D:x^2=0\}|$ and $n(D)=|D|-z(D)$. We show by induction on $t$ that for every integer $W\ge1$
\[ Wz(D)+n(D)\le B_t(W),\qquad B_t(W)=\begin{cases}Wq^{2t}&(t\text{ even}),\\ Wq^{2t-1}+2&(t\text{ odd}).\end{cases}\]
The case $W=1$ is the theorem. Call $x$ \emph{primitive} if one of its entries is a unit.

\smallskip\noindent\emph{No element of $D$ is primitive}, that is, $D\subseteq M_2((\pi))$. If $t=1$, then $D=\{0\}$. If $t=2$, then $|D|\le q^4$. Let $t\ge3$ and write $x\in D$ as $x=\pi x'$. Here $x'$ is determined modulo $\pi^{t-1}$, so its image $r(x)$ over $\bar R=R/(\pi^{t-2})$, a chain ring of index $t-2$ with the same $q$, is well defined, and $xy=0$ if and only if $r(x)r(y)=0$. Hence $E=r(D)$ satisfies the assumption over $\bar R$. If $x\ne y$ and $r(x)=r(y)=e$, then $e^2=0$; and $r(x)$ determines $x$ modulo $\pi^{t-1}$, so a fibre has at most $q^4$ elements. Thus $z(D)\le q^4z(E)$ and $n(D)\le n(E)$, and $Wz(D)+n(D)\le Wq^4z(E)+n(E)\le B_{t-2}(Wq^4)=B_t(W)$.

\smallskip Otherwise it suffices to show $Wz(D)+n(D)\le Wq^{2t-1}+2$, which is at most $B_t(W)$. A primitive $x$ can be written $x=P\,\mathrm{diag}(1,d)\,Q$ with $P,Q$ invertible.

\smallskip\noindent\emph{Some primitive $x\in D$ has $d\ne0$.} Write $d=u\pi^e$ with $u$ a unit and $e<t$. Each of $\{y:xy=0\}$ and $\{y:yx=0\}$ has at most $q^{2e}\le q^{2t-2}$ elements, both contain $0$, and $D$ is contained in their union together with $x$. Hence $|D|\le 2q^{2t-2}\le q^{2t-1}$.

\smallskip\noindent\emph{Every primitive element of $D$ has $d=0$.} Then $x=PE_{11}Q$, and $\ker x$ and $\operatorname{im}x$ are submodules of $R^2$ with $q^t$ elements each. Let $U$ be the set of primitive elements of $D$, $V=D\setminus U$, $L=\{x\in U:x^2=0\}$ and $N=U\setminus L$. For $x,y\in U$ we have $xy=0$ if and only if $\operatorname{im}y\subseteq\ker x$, that is, $\operatorname{im}y=\ker x$; in particular $x\in L$ if and only if $\operatorname{im}x=\ker x$. Consequently two distinct elements of $N$ have different images and different kernels.

If $L=\emptyset$, then $|N|\le3$: fix $b\in N$; every other $y\in N$ satisfies $\operatorname{im}y=\ker b$ or $\ker y=\operatorname{im}b$. If $x_0\in L$, then $\operatorname{im}x_0=\ker x_0=:K$, every $y\in N$ satisfies $\operatorname{im}y=K$ or $\ker y=K$, and so $|N|\le2$. Moreover every $y\in L$ has $\operatorname{im}y=K=\ker y$, since $x_0y=0$ or $yx_0=0$ if $y\ne x_0$. Writing $x_0=PE_{11}Q$, this forces $P^{-1}yQ^{-1}=\lambda E_{11}$, so $y=\lambda x_0$ with $\lambda$ a unit. Hence $|L|\le q^t-q^{t-1}$.

To bound $V$, fix $x=PE_{11}Q\in U$ and put $w=QyP$ for $y\in V$. Then $w$ has entries in $(\pi)$; $xy=0$ means that the first row of $w$ vanishes, and $yx=0$ that its first column vanishes. So $w_{11}=0$ and one of $w_{12},w_{21}$ is $0$. With $a=q^{t-1}$ this gives $|V|\le a(2a-1)$.

Finally $Wz(D)+n(D)\le W(|L|+|V|)+|N|$. If $L\ne\emptyset$, then $qa^2-\bigl((qa-a)+a(2a-1)\bigr)=(q-2)a(a-1)\ge0$, so $|L|+|V|\le qa^2$, and $|N|\le2$. If $L=\emptyset$, then $|V|+1\le qa^2$, $|N|\le3$ and $W\ge1$. In both cases $Wz(D)+n(D)\le Wqa^2+2$, and $qa^2=q^{2t-1}$.
\end{proof}

\begin{corollary}
Let $p$ be an odd prime and $t\ge1$. Then $\omega(\Gamma(\LL_{p^t}))$ equals $p^{2t}-1$ if $t$ is even and $p^{2t-1}+1$ if $t$ is odd.
\end{corollary}
\begin{proof}
By Hensel's lemma there are $a,b\in\Z_{p^t}$ with $a^2+b^2=-1$, and $i\mapsto\left(\begin{smallmatrix}a&b\\ b&-a\end{smallmatrix}\right)$, $j\mapsto\left(\begin{smallmatrix}0&1\\ -1&0\end{smallmatrix}\right)$ defines an isomorphism $\LL_{p^t}\to M_2(\Z_{p^t})$. Apply Theorem~\ref{matrix}.
\end{proof}

For $t=1$ this is \cite[Theorem~3.6]{rather}. The ring $M_2(R)$ is finite symmetric, and for even $t$ the value $q^{2t}-1$ is the bound of Theorem~\ref{main}. For odd $t$ the clique number is smaller than $q^{2t}-1$, except when $q=2$ and $t=1$, where Theorem~\ref{main} does not apply.

\section{Formal verification}
The results are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, in the repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{381244bf34d71a8133077ae55cdfedad7286cc51}
\end{center}
In \path{Proofs/ZdgQuaternion.lean}, Theorem~\ref{main} is \path{ZdgQuat.card_annihilating_le} and Theorem~\ref{lip} and Corollary~\ref{two} are \path{ZdgQuat.cliqueNum_eq} and \path{ZdgQuat.cliqueNum_two_pow}. In \path{Proofs/ZdgChain.lean}, Theorem~\ref{matrix} is \path{ZdgChain.cliqueNum_matrix} and the last corollary is \path{ZdgChain.cliqueNum_zdg_odd_prime_pow}. There a chain ring is described by $\pi$ generating the set of non-units, $\pi^t=0\ne\pi^{t-1}$ and $|R|=q^t$. All statements use Mathlib's \path{SimpleGraph.cliqueNum}. The files in \path{Proofs/Check} print the axioms: only \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude and other models) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}